\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{How many probabilities determine a low-rank quantum state?}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  An experimenter may choose each detector after reading the previous probabilities.
How many readings buy a uniform error bound, including at states of lower rank?
For complex states of rank at most \(k<m\) and dimension parameter \(D=2mk-k^2-1\),
we prove sharp adaptive counts of \(D+1\) and \(D+m-k\) for square-root and
linear accuracy. We also determine the price of restricting the detector rank on
pure states, characterize when a pair of bases admits stable completion, and give
an optimal pure-state construction with a single adjustable Fourier shift.

\end{abstract}

\section{Which readings can be trusted near zero?}
A small probability may be the square of a small amplitude. Reading it to
accuracy \(\epsilon\) can leave uncertainty of order \(\sqrt\epsilon\)
in the amplitude. The issue is whether feedback can remove this loss.
For rank two in dimension ten, the answer changes between 36 and 43 readings.
\begin{statementblock}{Theorem}{cost}{Sharp counts}

For a complex density matrix of rank at most \(k<m\), put \(D=2mk-k^2-1\). With adaptive rank-one detectors the sharp cost of exact recovery is \(D+1\) probabilities. This also buys error \(O_m(\sqrt\epsilon)\) under additive errors bounded by \(\epsilon\). Every better power through one costs exactly \(D+m-k\) probabilities. The linear guarantee holds against competitors of arbitrary rank.

\end{statementblock}

Exact adaptive identification by general expectations and fixed low-rank
recovery have different costs and exceptional sets~\cite{hw,wolf,wx,bdk}.
We compare the two-basis question with finite Fourier ambiguities and
earlier adaptive proposals~\cite{hag,peres,sun}, and the mask construction
with fixed diffraction and two-circle sampling~\cite{mask,circle}.
We count individual probabilities. Estimating them in quantum copies and
searching over candidate signs have separate costs.

\section{Which pairs of bases admit stable completion?}\label{sec:1}

Let \(m\ge2\). Start with a pure state \(X=xx^*\) with \(x\in\mathbb C^m\) a unit vector, so global phase is irrelevant. Use Frobenius distance between states. A basis setting gives all \(m\) probabilities \(|a^*x|^2\) for its orthonormal vectors \(a\). Every reported number may have arbitrary additive error of magnitude at most \(\epsilon\). An exponent \(\gamma\) means a deterministic protocol with uniform error at most \(C\epsilon^\gamma\), exact at zero. Settings may depend on previous replies. The counting upper bounds use finite lists of settings and do not need \(\epsilon\). An optional extra certification in Theorem 3 uses a continuously chosen direction. The lower bounds also apply if the design can change with \(\epsilon\).

\textbf{Theorem 1.} Take a prescribed first pair with coordinates \(x,Ux\), where \(U\) is unitary. The following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every square minor of \(U\) is nonzero.
\item
  The pair leaves finitely many pure states at \textbf{every} noiseless reply.
\item
  One adaptive third basis suffices for exponent one.
\item
  One adaptive third basis suffices for some exponent greater than \(1/2\).
\end{enumerate}

Such pairs exist in every dimension. Three settings are optimal even if the second setting is adaptive and one asks only for exact recovery. For a pair passing the test, the number of \textbf{individual} probabilities needed after it is one for exact recovery and \(m-1\) for every exponent in \((1/2,1]\).

\subsection{Why two can leave a circle}\label{why-two-can-leave-a-circle}

Condition 1 says equivalently that every nonzero vector has total support size at least \(m+1\) in the two bases. Indeed, a vector supported on \(s\) coordinates that vanishes in \(s\) designated rows of the other basis witnesses a singular minor, and conversely. Each individual minor is nonzero somewhere on the connected real analytic group \(U(m)\), by a permutation. Thus almost every pair works.

Suppose the minor on rows \(I\) and columns \(J\) is singular. Take a unit vector \(x\) supported in \(J\) with \(Ux\) zero on \(I\). The complementary minor is singular too, by the complementary minor identity for \(U^{-1}=U^*\). Thus a unit vector \(y\) exists supported in \(J^c\) with \(Uy\) zero on \(I^c\). Every state represented by \((x+e^{it}y)/\sqrt2\) gives the same two distributions.

There is also a local obstruction at \(x\) itself. The derivative of a basis distribution has rank at most its support size minus one, since zero entries have zero derivative and the sum is fixed. The first two distributions together contribute rank at most \(m-2\). A last basis adds at most \(m-1\), short of the real tangent dimension \(2m-2\).

We will use this derivative obstruction repeatedly. Follow the noiseless transcript at a state. If the chosen measurements have a common unit tangent in their kernel, move from \(x\) to \(x\cos t+w\sin t\) with \(w\perp x\) representing that direction, \(\|w\|=1\). State distance is \(\sqrt2|\sin t|\). Along the chosen path every probability changes by \(O(t^2)\) uniformly, since the measuring operators have norm at most one. The old transcript remains possible at \(t\) a small multiple of \(\sqrt\epsilon\). The same decisions on the two states rule out any better exponent. The state and tangent may depend on the protocol and on \(\epsilon\).

\subsection{Why the remaining ambiguities are finite}\label{why-the-remaining-ambiguities-are-finite}

The underlying fact holds for any finite complex tight frame, meaning here \(\sum_a aa^*=cI\) with \(c>0\). All pure-state fibers are finite precisely when there are no two nonzero vectors with disjoint frame supports. This last property is often called the complement property, since every partition of the frame must have at least one spanning side. Failure gives the circle above, with orthogonality following from tightness. For our two bases, condition 1 precludes disjoint supports by adding the two support bounds.

To prove sufficiency, extend the linear readings \(Z\mapsto a^*Za\) to all complex matrices. Their common kernel contains no nonzero rank-one matrix \(uv^*\), since vanishing would give disjoint supports for \(u,v\). Fix any nonzero output vector. The projective linear space mapping to its line has the projectivized kernel as a hyperplane, possibly empty. Its intersection with the projective variety of rank-one matrices is finite. Indeed a positive-dimensional projective variety meets every hyperplane, whereas our intersection avoids this one. Trace one then fixes the scalar. This proves condition 2. In particular a single further exact probability separates this finite list, since for each distinct pair \(X,Y\) the quadratic form \(a^*(X-Y)a\) is nonzero for almost every unit \(a\).

\subsection{One setting must repair all invisible tangents at once}\label{one-setting-must-repair-all-invisible-tangents-at-once}

Represent tangent vectors at \(X\) by \(w\in x^\perp\), using the derivative \(xw^*+wx^*\). Let \(W\) be the real kernel of the first measurements there. If \(w,iw\in W\), then

\[                     (a^*x)\overline{(a^*w)}=0\]

for every frame vector. Thus \(W\cap iW=0\) by the complement property, and \(\dim_{\mathbb R}W\le m-1\).

A generic orthonormal basis is injective in derivative on \(W\). To see this, choose complex orthonormal coordinates on \(x^\perp\) in which the purely imaginary coordinate plane misses \(W\) except at zero. Such coordinates exist because the unitary group acts submersively on the unit sphere. For a fixed unit \(w\) membership in that plane costs \(m-1\) real dimensions, while unit vectors of \(W\) have dimension at most \(m-2\). Equivalently, the incidence projects to a null set of coordinate choices by Sard\textquotesingle s theorem. Append these coordinates to \(x\), then mix the resulting basis by a real orthogonal matrix whose first column has no zeros, acting on coordinates. At \(x\) the new probability derivative vanishes exactly when the real parts of the mixed tangent coordinates vanish. Its kernel is precisely the chosen imaginary plane. This exhibits a nonzero maximal minor on \(W\), so almost every basis works by analyticity.

For each fixed first reply pair the finite list of candidates now permits \textbf{one} basis restoring every derivative and separating every distinct pair. The following argument gives a finite menu and a uniform Lipschitz error bound. In detail, if the cumulative readings failed to bound distance linearly in every neighborhood of that reply, a sequence of offending pairs would limit either to two indistinguishable candidates or to a killed unit tangent. More generally, fix an exact finite-depth protocol with separation and tangent injectivity at every leaf for the readings chosen along its path. A leaf has the same linear bound for all pairs whose readings lie sufficiently close to its transcript, by the preceding sequence argument. This holds vacuously near an inconsistent leaf by compactness.

Work backwards. At a given prefix keep the next batch fixed. Cover its compact reply box (padded by one) by the neighborhoods from the next step. Each can be taken to be a product of neighborhoods of past and new replies. Take a finite subcover in the new replies, intersect the corresponding neighborhoods of the past, and use the minimum tolerance and largest inverse constant. Break ties in a fixed order. Outside the box no state fits to error less than one. At the root this gives a finite menu. Minimize maximum discrepancy along the chosen path. For small errors both truth and fit are in the same leaf neighborhood and their readings differ by at most \(2\epsilon\). For larger errors use bounded diameter. This construction does not require knowing \(\epsilon\).

One may discard a last outcome determined by the sum. Conversely, at a first basis vector the first distribution has zero derivative and the second contributes at most \(m-1\). Hence at least \(m-1\) further scalar readings are necessary above exponent \(1/2\).

Finally, answer the first basis by the uniform distribution. The compatible states form a torus of dimension \(m-1\). The second basis is now fixed. Its probabilities, dropping the last one, give a continuous map to \(\mathbb R^{m-1}\). An injection would have open image by invariance of domain, impossible for this compact nonempty torus. This proves optimality even for exact recovery.

\subsection{Position and momentum}\label{position-and-momentum}

For the standard and cyclic Fourier bases the criterion holds precisely at prime \(m\). The prime case is Chebotarev\textquotesingle s minor theorem. For \(m=ab\) with \(a,b>1\), the rows \(0,a\) and columns \(0,b\) already give a singular minor. This concerns \textbf{all} distributions. A particular distribution, such as two uniform lists, can have different behavior.

The prime finite-ambiguity case follows already from \href{https://arxiv.org/pdf/0803.2629\#page=14}{Haagerup, Proposition 3.3, Lemma 5.1 and Theorem 5.3}. Shift a nonzero entry to position zero and normalize it to one. Feed the vector and its conjugate into his polynomial map, with the second Fourier factor reversed. The two measured distributions fix the output and properness gives finite fibers. \href{https://arxiv.org/pdf/2108.05752\#page=1}{Y. Wang, introduction and Section II} discusses Peres\textquotesingle s question and a construction excluding a null set. The \href{https://arxiv.org/abs/1802.00140}{withdrawn proposal of Sun et al.} anticipated resolving finite ambiguities by an adaptive binary setting. The point here is the exact criterion on an arbitrary pair and its equivalence to stable completion on every state. The theorem does not decide whether three fixed bases can work in a given dimension.

\section{What does a cap on rank cost?}\label{sec:2}

We now charge one unit per scalar probability \(x^*Ax\). Take real or complex states, and put \(\eta=1\) or \(2\) respectively. The real dimension of the projective state space is \(d=\eta(m-1)\). In a binary measurement the yes effect satisfies \(0\le A\le I\). The cap \(h\ge1\) is an integer and applies to the rank of this effect alone. In a projective measurement require also \(A^2=A\). The protocol may adapt after each scalar. Count the worst path length.

\textbf{Theorem 2.} Exact recovery and every exponent in \((0,1/2]\) cost \(d+1\), achievable with rank-one projections. For every exponent in \((1/2,1]\) the sharp cost is

\[          d+L,\quad L=\left\lfloor\frac{m-1}{r}\right\rfloor,\qquad
          r=
          \begin{cases}
           \min(h,\lfloor m/2\rfloor) & \text{for projections},\\
           \min(h,m-1) & \text{for effects}.
          \end{cases}\]

The linear upper bound may use rank exactly \(r\) throughout. In complex dimension five, for instance, linear error requires twelve rank-one probabilities, ten binary projective probabilities of arbitrary rank, or nine unrestricted binary probabilities.

\subsection{The two lower bounds}\label{the-two-lower-bounds}

The projective state manifold has nonzero top cohomology with mod-two coefficients. Even \(d\) adaptive continuous scalar readings cannot identify it. Briefly, a nonzero reduced Cech cohomology class in degree \(j>0\) forces a level carrying nonzero reduced cohomology in degree at least \(j-1\). Bisect the range, keeping a closed half on whose preimage the class survives. If neither half works, Mayer-Vietoris supplies a class on their intersection. If bisection never stops, continuity on nested compact sets gives a class on the limiting level. Iteration leaves at least two points.

For linear accuracy the first \(L\) readings can all be made stationary at a common state. For projections complement each as needed to have rank at most \(r\), inverting its reply. For effects with \(h<m\) use the given rank bound. Reply zero to each reduced reading. The common kernel has dimension at least \(m-Lr\ge1\) even when the choices depend on earlier replies. At any unit vector in it all these derivatives vanish. If full-rank effects are allowed, \(L=1\) and an eigenvector of the first effect gives the same conclusion. Fewer than \(d\) remaining probabilities leave a killed tangent. This proves the larger lower bound throughout \((1/2,1]\).

\subsection{A short rank-one protocol}\label{a-short-rank-one-protocol}

Read \(m-1\) coordinate probabilities and infer the last by normalization. Pick a coordinate \(j\) with largest estimated probability. For all sufficiently small \(\epsilon\), the true \(|x_j|\) is bounded below in terms of \(m\) alone. Fix phase so \(x_j>0\). In the real case the square roots of nonnegative parts of the estimated probabilities give all magnitudes within \(O(\sqrt\epsilon)\).

In the complex case use \(m-1\) more probabilities along \((e_j+e_i)/\sqrt2\), \(i\ne j\). Subtraction and division by the estimated \(x_j\) give the real parts within \(O(\epsilon)\). Subtract their squares from the diagonal estimates and take square roots of nonnegative parts. These give the absolute imaginary parts within \(O(\sqrt\epsilon)\). In both fields we have used \(d\) readings. Enumerating the missing signs and normalizing gives at most \(2^{m-1}\) candidates, one within \(O(\sqrt\epsilon)\) of the truth. At large errors leading to undefined steps one can return a fixed state.

One final probability suffices. For every list of at most \(2^{m-1}\) states choose a unit \(a\) such that

\[              |a^*(X-Y)a|\ge c_m\|X-Y\|_F\]

for every candidate pair. Indeed the tuple of normalized nonzero differences belongs to a compact product of unit spheres in the space of self-adjoint matrices, padding to a fixed length. At any tuple almost every \(a\) works with some positive margin. Continuity and a finite subcover give a common margin and a finite menu. Return the candidate fitting this probability best. Its reading is within \(O(\sqrt\epsilon)\) of the good candidate\textquotesingle s, so its distance from that candidate is of the same order. This proves the first count.

For linear accuracy with rank one simply measure both real and imaginary cross terms by the corresponding sum and phase-shifted sum projections in the complex case, or just the real terms in the real case. This costs \(m-1+d\) and uses two batches. This construction is closely related to \href{https://arxiv.org/pdf/1711.07585\#page=9}{Wang and Shang, Section 4, equation (7)}. Using the largest estimated coordinate and measuring all cross terms avoids a support decision under noise.

\subsection{Why higher rank saves readings}\label{why-higher-rank-saves-readings}

Use rank \(r\) projections, or for general effects take the smooth family of rank \(r\) positive semidefinite operators with operator norm strictly below one. These parameter manifolds are connected and semialgebraic. Set \(H=\eta r\). We need two facts.

\begin{itemize}
\tightlist
\item
  Any two different states are distinguished by almost every setting. The difference has a positive and a negative eigenvalue and rank two. A projection can contain the positive eigenvector and exclude the negative one. A positive multiple works for effects. Use real analyticity.
\item
  Fix a state and a real \(t\)-plane \(W\) in its tangent space. The settings whose derivative vanishes on \(W\) have real codimension at least \(\min(t,H)\).
\end{itemize}

For the second fact write \(v=(I-xx^*)Ax\). The derivative on \(w\) is \(2\operatorname{Re}(w^*v)\). Where \(v\ne0\), its direction is a submersion onto the unit sphere locally, by conjugating with transformations fixing \(x\). Vanishing on \(W\) therefore costs \(t\) dimensions or is impossible. Where \(v=0\), a projection either kills \(x\) or contains it in its image. The two codimensions in the Grassmannian are \(\eta r\) and \(\eta(m-r)\), both at least \(H\). For effects the kernel condition costs \(\eta r\) again. If \(x\) is in the image it costs \(\eta(m-r)\) to contain it and another \(\eta(r-1)\) independent real equations within the image to make it an eigenvector. Their sum is at least \(H\). This proves the fact.

\subsection{Spending the derivative losses}\label{spending-the-derivative-losses}

Design an exact tree first. Along any prefix partition the possible states into finitely many smooth connected real analytic semialgebraic pieces with constant kernel dimension \(t\) for the derivative of all previous readings on the \textbf{original} manifold. A piece of dimension \(s\) satisfies \(s\le t\), since it is in a common level. Initially \(s=t=d\).

A generic next setting has two simultaneous properties on all pieces. On a positive-dimensional piece it is nonconstant, by testing two points. Thus each reply reduces its dimension by at least one, by analyticity. On a piece with \(t>0\) the subset on which the new reading kills the entire old kernel has dimension at most

\[                            s-\min(t,H).\]

A negative bound means empty. Indeed in the incidence of state and setting this is the preceding codimension estimate at each state. Projecting to settings gives the claim by the semialgebraic fiber dimension theorem. Repartition after each reply, distinguishing a miss, where \(t\) stays unchanged, from a hit, where \(t\) decreases by one. A zero kernel stays zero.

After \(d\) steps each fiber is finite since \(s\) decreases until zero. Follow any surviving point with final \(t>0\). Its final \(t\) equals the number of misses. Misses with \(t\ge H\) each spend at least \(H\) of the original \(d\) dimensions. A miss with \(0<t<H\) can occur only when \(s=t\), and gives \(s=0\). It must be the only miss. Indeed before the first miss \(s\le t\), and after any miss \(s<t\) persists through hits for as long as \(t>0\). With \(s=0\) no further miss is possible. Hence final \(t\le L\).

Now choose \(L\) further settings for this finite list. Generic choices separate all candidates and successively reduce every positive derivative kernel by one, by the same facts at dimension zero. The finite-tree argument converts these exact paths to a uniform linear estimate with a finite menu. This proves Theorem 2.

\subsection{Scope of the comparison}\label{scope-of-the-comparison}

\href{https://arxiv.org/pdf/1604.06277\#page=2}{H. Wang et al., Section II A} already achieve \(2m-1\) exact adaptive expectations for all complex pure states, even with uniqueness among mixed states. Their observable construction divides by the first nonzero amplitude. The distinction here is uniform error on the pure model and the admissible rank of a binary effect. \href{https://arxiv.org/pdf/1605.08034\#page=23}{Wang and Xu, Theorem 4.4} give generic complex phase retrieval with \(4m-4\) fixed projections of prescribed nontrivial ranks. That setting has no feedback. Neither the existence proof above nor the sign enumeration gives an efficient reconstruction guarantee. The noise here is additive in probabilities, which matters near zero. Bounds for noise in amplitudes or a specified number of quantum copies require a separate analysis.

\section{All state ranks with rank-one detectors}\label{sec:3}

Suppose the unknown density matrix \(X\) is positive semidefinite of trace one, over the same fields. Its rank is at most \(k<m\). There is no lower bound on its positive eigenvalues. Put

\[             D_k=k-1+\eta\sum_{i=1}^k(m-i).\]

This is the real dimension at rank \(k\). For complex states it is \(2mk-k^2-1\). Each scalar is a rank-one probability \(a^*Xa\) with \(\|a\|=1\).

\textbf{Theorem 3.} The worst-case counts over all adaptive protocols are

\[\begin{array}{c|c}
 \text{accuracy} & \text{probabilities}\\ \hline
 \text{exact or }0<\gamma\le1/2 & D_k+1\\
 1/2<\gamma\le1                 & D_k+m-k .
\end{array}\]

The linear protocol works simultaneously for all \(k\) by stopping the same sequence after \(k\) columns. At that time \textbf{every} trace-one positive matrix consistent with the error bound is within \(C_m\epsilon\) of the rank-bounded truth, whatever the competitor\textquotesingle s rank. Thus the second count is optimal also with this stronger requirement. The first count assumes the rank promise when comparing candidates. One additional reading there suffices to certify square-root error against arbitrary ranks. We do not assert necessity of that extra reading.

The linear protocol uses only coordinate and two-coordinate projections, at most \(k+1\) batches and elementary matrix operations. Its constants can grow with rank. For instance a complex rank-at-most-two state in dimension ten has \(D_2=35\). The two prices are 36 and 43. Without a rank restriction all entries use \(m-1+\eta\binom m2\) probabilities, the full dimension, which is necessary already on a small open ball by following a common kernel through its center.

\subsection{Two obstructions survive rank singularities}\label{two-obstructions-survive-rank-singularities}

At rank \(k\) choose a positive principal block of size \(k\). Its entries and the off-block rectangle determine the rest by zero Schur complement. This gives smooth charts of dimension \(D_k\) after imposing trace. The lower-rank part has codimension at least \(1+\eta(m-k)\ge2\) when nonempty. The compact space of rank at most \(k\) therefore has nonzero top cohomology over the field of two elements. Indeed triangulate this semialgebraic space compatibly with the lower-rank part. Each open codimension-one simplex lies in the manifold part, so exactly two top simplices meet there, by the local homology of a manifold. Summing all top simplices gives a nonzero mod-two cycle. On a finite complex ordinary and Cech cohomology agree. The continuous lower bound now requires \(D_k+1\) readings.

For the stronger bound reply zero to the first \(m-k\) rank-one probabilities. Take \(X\) to be \(1/k\) times the projection onto any \(k\)-plane orthogonal to all these measured vectors. These probabilities are stationary on the rank-\(k\) stratum. Fewer than \(D_k\) further readings leave a killed unit tangent. The Taylor obstruction is uniform because the possible base points form a compact subset of that smooth stratum and all measuring operators have norm one. This argument also permits noise-dependent designs.

\subsection{A stable column update even when the pivot vanishes}\label{a-stable-column-update-even-when-the-pivot-vanishes}

Read \(m-1\) diagonals, inferring the last by trace. A selected column on the remaining indices costs \(\eta\) scalar probabilities for each other index there. The same two-coordinate projections as before recover its off-diagonal entries using the original diagonal estimates. Every accessed entry has error at most \(4m\epsilon\).

Maintain a sum \(\widehat B\) of positive rank-one updates, initially zero. Subtract it from observed entries to estimate the residual. Choose an unused index \(p\) of largest estimated residual diagonal. Read its column on the unused indices. Let \(b\) be the positive part of the estimated pivot. Use \(u_p=b\) and project each of the other estimated residual column entries onto the disk of radius \(2b\) about zero, obtaining \(u_i\). Use zeros on previously used indices. Add \(uu^*/b\) to \(\widehat B\), interpreted as zero when \(b=0\), and retire \(p\).

For any positive matrix fitting the observed probabilities within \(\epsilon\), compare this computation with exact elimination in the \textbf{same} pivot order. Write that matrix as \(B+S\), initially \(S=X\) when comparing with the truth. Its pivot is \(s=S_{pp}\), its residual column is \(v=Se_p\). Move \(vv^*/s\) from \(S\) to \(B\) when \(s>0\), and move zero otherwise. The residual stays positive semidefinite, loses one rank at positive pivots and vanishes on retired indices.

Suppose the entry errors in the residual estimates are at most \(\delta\) and put \(M=\max S_{ii}\) on unused indices. Then \(s\ge M-2\delta\), \(|b-s|\le\delta\). If \(M\le4\delta\), every exact update entry has modulus at most \(M\) by positivity, and every computed one at most \(4b\le20\delta\). If \(M>4\delta\) then \(s>M/2\), \(|v_i|\le2s\) and \(|u_i-v_i|\le3\delta\) by the disk projection and the radius change. On \(|u_i|\le2b\) the update is Lipschitz down to zero. Indeed replacing the two numerator factors and the denominator gives

\[       \left|\frac{u_i\overline u_j}{b}
                 -\frac{v_i\overline v_j}{s}\right|
       \le 2|u_i-v_i|+2|u_j-v_j|+4|b-s|.\]

For this inequality subtract first the term with \(u_i\overline v_j/b\), change its denominator to \(s\), then change \(u_i\) to \(v_i\). Thus each update errs by at most \(24\delta\). Starting at \(\delta=4m\epsilon\) we may multiply the bound by 32 per step to include the accumulated errors. All estimates are independent of the smallest positive eigenvalue.

On a rank-at-most-\(k\) truth, after \(k\) steps the exact residual is zero or a zero pivot occurred. At such a pivot \(M\le2\delta\) and later residual diagonals can only decrease. Thus the remaining estimated diagonals are \(O_m(\epsilon)\). They are the \textbf{same data} for any consistent competitor. The comparison just proved forces that competitor\textquotesingle s remaining exact diagonals to be \(O_m(\epsilon)\) as well. Its entire positive residual is then of this order. Adding the update error proves the linear assertion. One may return a nearest density matrix to \(\widehat B\), or minimize discrepancy over all density matrices. The total count is

\[                     m-1+\eta\sum_{i=1}^k(m-i)=D_k+m-k .\]

\subsection{Saving all but one reading of the excess}\label{saving-all-but-one-reading-of-the-excess}

Run only \(k-1\) full updates. The exact residual on the remaining \(m-k+1\) indices is now \(zz^*\) or has norm \(O_m(\epsilon)\) because of a zero pivot. In the latter case use \(z=0\) and absorb the discrepancy into the entry errors. All its diagonal estimates are available. Pick the next pivot in the same way. In the complex case read only the real components of this residual column, at cost \(m-k\). In the real case use no extra readings yet. Exactly \(D_k\) readings have now been made.

There is a finite sign list of vectors, one within \(O_m(\sqrt\epsilon)\) of \(z\) up to phase. In the real case just use the diagonal square roots. In the complex case use \(\sqrt b\) at the pivot and divide the estimated real column components by \(\sqrt b\) to get the other real parts, clipping to the magnitudes from the diagonal estimates. At \(b=0\) use zero real parts. Obtain the absolute imaginary parts by the nonnegative square-root rule. To check uniformity put \(M=\max|z_i|^2\) and let \(\delta=O_m(\epsilon)\) bound the entry errors. For \(M\le4\delta\) all candidate norms are \(O_m(\sqrt\delta)\). Otherwise \(b\) and the true pivot are comparable to \(M\). Before clipping the real errors are \(O(\delta/\sqrt M)\), by the column bound and the square-root difference at the pivot. Their squared values therefore err by \(O(\delta)\), still true after clipping. Taking the missing square roots gives the claim.

Write \(Z=zz^*\). Fit a last rank-one probability to the candidates \(\widehat B+uu^*\) by the finite-list separation rule of Theorem 2. Its proof works for arbitrary self-adjoint candidates. The good candidate\textquotesingle s residual matrix is within \(O_m(\sqrt{M\delta}+\delta)\) of \(Z\). The selected candidate therefore obeys the same bound, using also \(\|\widehat B-B\|_F=O_m(\epsilon)\). This proves the square-root count, including exact recovery. Only this last choice requires considering exponentially many signs.

For the optional certification measure the projection \(\Pi\) onto the selected vector \(u\), choosing any remaining axis if \(u=0\). We have

\[               {\mathrm{tr}}((I-\Pi)Z)=O_m(\delta).\]

If \(\|z\|^2\le\delta\) this is immediate. Otherwise \(\|(I-\Pi)Z\|_F^2=\|z\|^2\,{\mathrm{tr}}((I-\Pi)Z)\) and \((I-\Pi)uu^*=0\) give the estimate. Now every consistent competitor has the same residual trace and \(\Pi\) reading up to \(O_m(\delta)\) by the column comparison. Its positive residual also has only \(O_m(\delta)\) trace outside \(\Pi\). Positivity bounds the off-block entries by \(O_m(\sqrt\delta)\), proving the asserted certification.

\subsection{Relation to matrix completion}\label{relation-to-matrix-completion}

\href{https://arxiv.org/pdf/1605.02109\#page=10}{Baldwin, Deutsch and Kalev, Proposition 1 and Appendix B} already exploit positivity, diagonals and Schur completion for uniqueness against arbitrary positive competitors. Their fixed blocks can have singular-minor failure sets. Selecting a large residual diagonal is classical pivoted Cholesky. The claims here concern the exact adaptive probability prices, the uniform update at arbitrarily small pivots and the square-root endpoint. They allow the number of settings available offline to exceed the number used. They do not compare sample efficiency with compressed sensing or collective measurements.

\section{Optimal scalar counts with a single adjustable Fourier shift}\label{sec:4}

The detectors in Theorems 1 and 2 allow arbitrary vectors. Consider instead one-dimensional coded diffraction. A mask is a diagonal transmission with moduli at most one. Read the \(m\) intensities after a unitary discrete Fourier transform. Do not renormalize by the transmitted power. The input is a unit vector in \(\mathbb C^m\).

\textbf{Theorem 4.} Fix any \(0<\rho<1\) and put \(\omega=e^{2\pi i/m}\). Use three masks, with the following entries at coordinate \(j=0,\ldots,m-1\):

\[                    1,\quad e^{\pi i j/m},\qquad
                    \rho^j e^{i j\theta}.\]

Only \(\theta\) depends on observations, and a menu of \(2m-1\) angles suffices. The first two patterns plus \textbf{any prescribed \(m-1\) pixels} of the third suffice for uniform linear error. One pixel of the third suffices for exact recovery. Omit one pixel from each of the first two by normalization. Thus the two counts are \(3m-3\) and \(2m-1\), respectively optimal even against unrestricted adaptive rank-one scalar readings. For \(m\ge4\), three masks are necessary for every exponent above \(1/2\) even if arbitrary passive diagonal masks are available and every output pixel is read.

\subsection{Why attenuation suffices with just one adjustable angle}\label{why-attenuation-suffices-with-just-one-adjustable-angle}

Write \(P(z)=\sum_{j=0}^{m-1}x_j z^j\). Intensities multiplied by \(m\) are \(|P(z)|^2\) at the grid \(z=\omega^l\) multiplied by the relevant shift \(1,e^{\pi i/m},\rho e^{i\theta}\). For the first pair any \(m\) of the combined evaluation vectors are independent by Vandermonde. Thus their fibers are finite by Theorem 1. Their \(2m\) samples determine the entire intensity on the unit circle since the trigonometric degree is at most \(m-1\).

Distinct states in a common fiber differ in intensity almost everywhere on \(|z|=\rho\). Indeed equality on that whole circle would make their polynomial ratio \(R\) have modulus one on both circles where defined. Let \(\widetilde R\) denote conjugation of coefficients. The rational identities

\[                   R(z)\widetilde R(r^2/z)=1,\quad r=1,\rho\]

would force invariance under a nontrivial dilation, hence constancy by Laurent expansion at zero. A single generic angle therefore distinguishes the finite list even at one pixel.

The local issue is harder. A common \textbf{infinitesimal} ambiguity of the first two masks may have to be resolved in many directions at once by that same one angle. Complexify the real derivative kernel. Its elements have polynomial pairs \((U,V)\), complex linear combinations of \((U,\widetilde U)\) for genuine tangents with coefficient vectors perpendicular to \(x\). The derivative identity on the first circle is

\[                 U(z)\widetilde P(1/z)+P(z)V(1/z)=0 .\]

Put \(R=U/P\). On the inner circle the infinitesimal intensity change becomes the Laurent polynomial

\[      L(z)=P(z)\widetilde P(\rho^2/z)
                      \big(R(z)-R(z/\rho^2)\big).              \tag{1}\]

This follows by direct substitution for \(V\) using the first identity. No division at an observed zero is needed.

Let \(n=\deg P\), and let \(j_0\) be its lowest occupied exponent. The pair maps injectively to \(U\) modulo multiples of \(P\). Indeed such a multiple must vanish by perpendicularity and then \(V=0\). Subtract a multiple of \(P\) to clear the coefficient of degree \(n\) in each \(U\), which does not change (1). Pick a basis with distinct leading degrees \(h\) among \(0,\ldots,m-1\) excluding \(n\). In (1) the top exponent at infinity is \textbf{exactly} \(h-j_0\). The leading term of the difference in parentheses has degree \(h-n\) and survives because \(1-\rho^{-2(h-n)}\ne0\).

For each basis direction evaluate \(L\) on the retained \(m-1\) pixels at \(z=\rho\zeta\omega^l\). Treat \(\zeta\) as a variable. The leading coefficient vectors of the columns are nonzero multiples of the Fourier columns with indices \(h-j_0\) modulo \(m\). All are independent even after the one row deletion. Indeed on all \(m\) rows they omit at least one Fourier column, and no nonzero vector supported on one row is orthogonal to that omitted column. A maximal minor with nonzero leading coefficient is therefore a nonzero Laurent polynomial in \(\zeta\). Except for finitely many angles the third pattern resolves every infinitesimal ambiguity at this state.

At any exact first reply, only finitely many angles modulo \(2\pi\) are bad for any candidate, tangent test or pair test. Take the union of tests for all choices of a deleted pixel and all choices of the single pixel for exact recovery. These are semialgebraic relations in the reply and the point \(\zeta\) of the unit circle. The first reply space has real dimension at most \(2m-2\). Thus the tuples of \(2m-1\) angles all bad at some common reply form a lower-dimensional subset, by finite fibers. A generic fixed list of this length works everywhere. For linear error choose the angle on a neighborhood of each reply with margin as in Theorem 1. Each retained intensity is a known positive multiple of a rank-one probability. Normalizing individual detector vectors changes only known scales in the scalar comparison.

To prove the mask lower bound take a state killed by the first mask if it is singular. Otherwise choose a unit input with just one nonzero output pixel after that mask and the Fourier transform. In either case the first pattern has derivative rank at most one. A second mask, even chosen on that transcript, contributes at most \(m\). For \(m\ge4\) the sum is less than \(2m-2\). The same uniform square-root obstruction applies.

\subsection{What feedback changes}\label{what-feedback-changes}

\href{https://arxiv.org/pdf/1109.0573\#page=11}{Candes, Eldar, Strohmer and Voroninski, Theorem 3.1} give three specified patterns under a nonvanishing Fourier hypothesis. \href{https://doi.org/10.1109/SAMPTA.2017.8024411}{Pohl, Li and Boche} already use two circles for all polynomials, with \(4m-4\) fixed samples. Here the single shift restores both separation and tangent rank on the undersampled inner circle. The guarantee includes Fourier zeros and multiple roots. There is no claim of an efficient decoder or good large-\(m\) conditioning. The last mask has genuine amplitude variation. Phase-only masks through this same Fourier device cannot distinguish even the coordinate spikes, regardless of feedback.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the arguments, compared prior work and drafted the text. A separate AI
reader examined the central argument. There has been no external
peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}